\documentclass[12pt]{article}
\usepackage{mathrsfs}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem}
\usepackage{tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdfauthor={Zhenyu Sun},
  pdftitle={Strict resizing and judgmental fixed points in univalent type theory}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\C}{\mathsf{isContr}}
\newcommand{\Prp}{\mathsf{isProp}}
\newcommand{\Set}{\mathsf{isSet}}
\newcommand{\id}{\mathsf{id}}
\newcommand{\El}{\mathsf{El}}
\newcommand{\ap}{\mathsf{ap}}
\newcommand{\tr}{\mathsf{tr}}
\newcommand{\refl}{\mathsf{refl}}
\newcommand{\nd}{\mathsf{node}}
\newcommand{\out}{\mathsf{out}}
\newcommand{\tagg}{\mathsf{name}}
\newcommand{\lc}{\mathsf{leaf}}
\newcommand{\sq}{\mathsf{squash}}
\newcommand{\defeq}{\coloneqq}
\newcommand{\Ind}{\mathsf{Ind}}
\newcommand{\pt}{\mathbf{1}}
\newcommand{\B}{\mathbf{2}}
\newcommand{\no}{\mathbf{0}}
\newcommand{\F}{\mathcal F}
\newcommand{\RR}{\mathsf{RR}}
\newcommand{\NN}{\mathbb N}
\newcommand{\ext}{\mathsf{ext}}
\newcommand{\rec}{\mathsf{rec}}
\newcommand{\ev}{\mathsf{ev}}
\newcommand{\QB}{Q_{\B}}
\newcommand{\enquote}[1]{\textquotedblleft#1\textquotedblright}
\title{Strict resizing and judgmental fixed points\\in univalent type theory}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In a univalent universe, the paths starting at the two-element type
form a contractible space. Precompose each path with the loop
corresponding to the transposition. Every fixed-point path for this
operation projects to a conjugate of that loop.
A judgmental fixed point would give a path with constant projection.

We use this obstruction to adapt Coquand's tree paradox to contractible
arities. In cumulative univalent type theory with function extensionality
and a specified recursive higher inductive type computing judgmentally
on points, each of Voevodsky's three strict resizing rules implies the
empty type. The diagonal requires just one contractible type to be a
strict retract of a branch type. We also obtain the contradiction
from a localization with point computation, an extra computation for
natural numbers, or a strict extension property in a model.
In the core with any one of the rules, a variant of Hurkens' term
has no pure $\beta$-normal form. Conversion after erasing abstraction
domains turns it into a judgmental fixed point.
\end{abstract}

\tableofcontents

\section{Introduction}\label{s:intro}

A contractible type $T$ can always be represented in a smaller
universe by the unit type. Consider what happens to a tree with
branches $u:T\to W$ under this replacement. The new tree retains
the single branch $u(c)$ at the center $c$ of $T$. For every $t:T$
we can prove $u(c)=u(t)$, but the reconstructed function need not
compute to $u(t)$ at a variable $t$. A rule that places $T$ itself
in the smaller universe lets us keep $u$ with its original computation.

Voevodsky proposed three resizing rules in his Bergen lecture
\cite[slides 10 and 19]{Voe}. His set-theoretic interpretation did not
satisfy univalence \cite[slide 20]{Voe}. De Jong and Escard\'o
\cite[p.~8:3]{dJE} distinguished the consistency question for the rules
from the corresponding question for axioms asserting the existence of
small representatives. The distinction is already visible in the
branch at $t$.

\subsection{The rules and the main result}\label{s:rules}
We use cumulative Russell universes
$\U_0:\U_1:\U_2$, with univalence for $\U_0$ and $\U_1$.
Write $\V=\U_1$. The core has dependent products and sums, intensional
identity types, the empty type $\no$, the unit type $\pt$, and the
two-element type $\B$, with $\no,\pt,\B:\U_0$. We use the usual
eliminators across these levels, their judgmental $\beta$-rules
and dependent function extensionality. This lets us
state the computation hypotheses without relying on judgmental
$\eta$-laws. Type formers are independent of the level at which they
are used. We write $\equiv$ for judgmental equality and $=$ for the
identity type. All additional rules are stable under substitution.

Put
\[
 \begin{gathered}
 \C(X)\defeq\sum_{x:X}\prod_{y:X}(x=y),\\
 \Prp(X)\defeq\prod_{x,y:X}\C(x=y),\qquad
 \Set(X)\defeq\prod_{x,y:X}\Prp(x=y).
 \end{gathered}
\]
Here $\Prp$ denotes homotopy level one \cite[slide 6]{Voe}.
Equivalently, a proposition is a type any two of whose elements are
equal. We use the standard facts that $\C(X)$ and $\Prp(X)$ are
propositions, that dependent products of contractible types are
contractible, and that a sum with contractible base and contractible
fibers is contractible \cite[\S\S 3.3, 3.11 and 7.1]{HoTT}.

Here are the instances of the rules that suffice. In each conclusion
the expression being assigned a universe is unchanged.
\begin{description}[leftmargin=3.8em,style=multiline,labelwidth=3.2em]
\item[$\RR1$] Given $X:\V$ and a proof of $\Prp(X)$, infer $X:\U_0$.
\item[$\RR2$] For $\Omega_1\defeq\sum_{X:\V}\Prp(X)$, infer
$\Omega_1:\U_0$, retaining its original pairing and projection rules.
\item[$\RR3$] Given $X:\V$ with $\Set(X)$ and a surjection onto $X$
from a type in $\U_0$, infer $X:\U_0$.
\end{description}
For $\RR3$ we use a map from $\pt$ with a specified point in
each fiber. This also suffices for mere surjectivity.

For $K:\V$ and $\El:K\to\V$, consider a higher inductive type
$W:\V$ with constructors
\begin{equation}\label{eq:hit}
 \lc:W,\qquad
 \nd:\prod_{k:K}(\El(k)\to W)\to W,\qquad
 \sq:\prod_{v,w:W}(v=w).
\end{equation}
We assume dependent elimination into $\V$ with judgmental computation
at the point constructors. In particular, the method for $\nd(k,u)$
has access to the input $u$ as well as the induction hypotheses.
Section~\ref{s:tree} gives the precise use of this assumption.

\begin{theorem}\label{t:rr}
Assume the core and one of $\RR1$, $\RR2$ or $\RR3$.
If \eqref{eq:hit} with the stated eliminator is available for the
family $K,\El$ of Lemma~\ref{l:codes} for that rule, then $\no$ has a term.
For $\RR1$ and $\RR3$ only the restriction to contractible types
is needed. For $\RR2$ the one judgment $\Omega_1:\U_0$ suffices.
\end{theorem}

\subsection{The role of the fixed point}
Coquand's paradox of trees \cite{Coq} exploits a tree whose branches
encode its own membership relation. In the formulation of
Escard\'o \cite[module \texttt{coquand}]{Esc}, the diagonal gives
maps $s:(A\to Q)\to A$ and $r:A\to(A\to Q)$ with
$r(s(g))\equiv g$. Self-application then gives a judgmental fixed
point of any $f:Q\to Q$. With unrestricted arities one can take
$Q=\no$.

Our proof that the required arity is contractible uses a contraction
of $Q$. We therefore cannot use the usual test $Q=\no$. The replacement
is the based path space
\[
                 \QB\defeq\sum_{X:\U_0}(\B=X).
\]
A point records a type together with a particular identification of
its two elements. Interchanging the elements changes that identification
while leaving the type fixed. A path to the resulting point must move
in the universe. The next section computes this motion, which is
precisely what a judgmental fixed point would suppress.

The proof of Theorem~\ref{t:rr} is completed in Section~\ref{s:tree}.
Sections~\ref{s:nat} and~\ref{s:models} obtain the same obstruction
from an extra law for natural number elimination and from a lifting
property, respectively. Section~\ref{s:loop} returns to the core to separate
indefinite unfolding from a fixed point.

\section{The projection of a fixed-point path}\label{s:vertical}

For $b:B$ put $Q_b\defeq\sum_{x:B}(b=x)$ and write
$\pi:Q_b\to B$ for the first projection. A loop $\ell:b=b$ acts by
\[
       N_\ell(z)\defeq(\pi z,\ell\cdot\pi_2z).
\]
In $p\cdot q$ we traverse $p$ first. Based path induction contracts
$Q_b$ to $(b,\refl_b)$. Thus for every $z:Q_b$ there is a path
$h:z=N_\ell(z)$. Since $\pi(N_\ell(z))\equiv\pi z$, the projection
$\ap_\pi(h)$ is a loop. We call $h$ \emph{vertical} if this loop
is equal to $\refl_{\pi z}$.

\begin{lemma}\label{l:loop}
Let $z:Q_b$ and put $p\defeq\pi_2z$. For every $h:z=N_\ell(z)$,
\begin{equation}\label{eq:conjugate}
              \ap_\pi(h)=p^{-1}\cdot\ell\cdot p.
\end{equation}
A vertical fixed-point path at $z$ exists if and only if
$\ell=\refl_b$.
\end{lemma}
\begin{proof}
By dependent sum elimination it suffices to treat $z\equiv(x,p)$.
The second coordinate of $h$ identifies the transport of $p$ along
$\ap_\pi(h)$ with $\ell\cdot p$.
Transport of $p$ in $y\mapsto(b=y)$ along $q:x=y$ is $p\cdot q$,
by path induction. Hence
\[
              p\cdot\ap_\pi(h)=\ell\cdot p.
\]
Cancelling $p$ on the left gives \eqref{eq:conjugate}. If the
projection is reflexive, right cancellation gives $\refl_b=\ell$.
Conversely, when $\ell=\refl_b$, the unit law gives $p=\ell\cdot p$.
Applying $q\mapsto(x,q)$ gives the desired path. Its projection is
reflexive by path induction, since $q\mapsto\pi(x,q)$ is constant.
\end{proof}

Take $B=\U_0$ and $b=\B$. Let $\ell$ be the path given by univalence
for the equivalence interchanging $0,1:\B$. Transport of $0$ in the
family $X\mapsto X$ along $\ell$ is equal to $1$
\cite[\S 2.10]{HoTT}. Since $0\ne 1$, this proves $\ell\ne\refl_{\B}$.
We write $N$ for this $N_\ell$. Only the propositional computation
law for univalence has been used.

\begin{corollary}\label{c:fixed}
A term $z:\QB$ with $z\equiv N(z)$ yields a term of $\no$.
\end{corollary}
\begin{proof}
By conversion, $\refl_z$ has type $z=N(z)$. Its projection computes
to $\refl_{\pi z}$, contradicting Lemma~\ref{l:loop}.
\end{proof}

We can now see where the diagonal needs a computation rule.

\begin{proposition}\label{p:retract}
Let $A,Q$ be types and suppose that
\[
 s:(A\to Q)\to A,\qquad r:A\to(A\to Q),\qquad r(s(g))\equiv g
\]
for a variable $g:A\to Q$. Every $f:Q\to Q$ then has a judgmental
fixed point. In particular, these data for $Q=\QB$ imply $\no$.
\end{proposition}
\begin{proof}
Define $d(a)\defeq f(r(a)(a))$ and $a_*\defeq s(d)$. Then $z\defeq d(a_*)$
satisfies
\begin{equation}\label{eq:fixed}
      z\equiv f(r(s(d))(a_*))\equiv f(d(a_*))\equiv f(z).
\end{equation}
For $Q=\QB$ take $f=N$ and apply Corollary~\ref{c:fixed}.
\end{proof}

Suppose instead that we have paths $\beta_g:r(s(g))=g$. For $Q=\QB$
and $f=N$, put $v\defeq r(s(d))(a_*)$. Evaluation at $a_*$ gives
\[
 q\defeq\ap_{\ev_{a_*}}(\beta_d):v=z,\qquad
 h\defeq\ap_N(q):z=N(z).
\]
Indeed $z\equiv N(v)$, so $\pi v\equiv\pi z$. For any path $q$
we have $\ap_\pi(\ap_N(q))=\ap_\pi(q)$ by path induction, since
$\pi(N(y))\equiv\pi y$. Thus \eqref{eq:conjugate} gives, for $p\defeq\pi_2z$,
\begin{equation}\label{eq:defect}
             \ap_\pi(q)=p^{-1}\cdot\ell\cdot p.
\end{equation}
Thus even a single computation path $\beta_d$ whose evaluation has
reflexive projection would give a contradiction. Contractibility of
$\QB$ supplies the paths $\beta_g$ by function extensionality.
Equation~\eqref{eq:defect} determines exactly what their evaluation
must do.

\section{The diagonal with contractible arities}\label{s:diag}

Fix $K:\V$ and $\El:K\to\V$. We think of $k:K$ as a label, of
$\El(k)$ as the type indexing its branches, and of
\[
                  \F(X)\defeq\sum_{k:K}(\El(k)\to X)
\]
as one layer of a tree. Suppose $W:\V$ is contractible and we can
form and inspect a node by maps
\[
 \nd:\prod_{k:K}(\El(k)\to W)\to W,\qquad
 \out:W\to\F(W).
\]
Write $k_v\defeq\pi_1(\out(v))$ and $u_v\defeq\pi_2(\out(v))$.
For $v,w:W$ set
\begin{equation}\label{eq:e}
              e(v,w)\defeq\sum_{t:\El(k_v)}(u_v(t)=w).
\end{equation}
An element of $e(v,w)$ records a branch of $v$ and a path from its
value to $w$. Keeping the branch index in this sum will allow us to
recover a function from a witness of $e(w,w)$.

First suppose $\out(\nd(k,u))\equiv(k,u)$. For a contractible
$Q:\V$ consider
\[
                   T\defeq\sum_{w:W}(e(w,w)\to Q).
\]
This type is contractible whatever the types $e(w,w)$ may be.
If some label $k$ has $\El(k)\equiv T$, we may form
$R\defeq\nd(k,\pi_1)$. The return type at $R$ now computes to
\begin{equation}\label{eq:unfold}
             e(R,R)\equiv\sum_{t:T}(\pi_1t=R).
\end{equation}
The right side is the fiber of a projection. A point of this fiber
contains a function which, after transport to $R$, has domain
$e(R,R)$ itself.

Two relaxations will be useful. The branch type may contain
$T$ as a strict retract. Also, inspecting a node may display each
branch through a fixed map $E:W\to W$. For the trees of
Section~\ref{s:tree}, $E$ is the identity. For the sequences of
Section~\ref{s:nat}, $E$ writes out the coordinates of a sequence.

\begin{theorem}\label{t:diag}
Let $W,Q:\V$ be contractible. Suppose the maps $\nd,\out$ above
and a map $E:W\to W$ satisfy the judgmental equations
\begin{equation}\label{eq:out}
       k_{E(\nd(k,u))}\equiv k,\qquad
       u_{E(\nd(k,u))}(t)\equiv E(u(t)).
\end{equation}
With $e$ as in \eqref{eq:e}, form
\[
     D(v)\defeq e(v,v)\to Q,\qquad
     T\defeq\sum_{w:W}D(Ew).
\]
Then $T$ is contractible. If there are $k:K$ and maps
\begin{equation}\label{eq:split}
       i:T\to\El(k),\qquad j:\El(k)\to T,\qquad
       j(i(t))\equiv t,
\end{equation}
every endomorphism of $Q$ has a judgmental fixed point.
\end{theorem}
\begin{proof}
Each $D(v)$ is contractible by function extensionality and the
contraction of $Q$. The contraction of $W$ gives that of the sum $T$.
Now fix the data of \eqref{eq:split}. Put
\[
 R\defeq\nd(k,\lambda x.\,\pi_1(j(x))),\qquad A\defeq e(ER,ER).
\]
Inspecting $ER$ by \eqref{eq:out} gives the analogue of
\eqref{eq:unfold},
\begin{equation}\label{eq:unfoldE}
            A\equiv\sum_{x:\El(k)}\bigl(E(\pi_1(j(x)))=ER\bigr).
\end{equation}
The types have been formed in the order $e,D,T,R,A$. In particular,
the definition of $T$ makes no reference to $R$.

Since $D(ER)\equiv A\to Q$, a function $g:A\to Q$ gives a pair
$(R,g):T$. Encode that pair as a branch. In the opposite direction,
decode the branch and transport its function along the recorded path.
Explicitly,
\begin{align*}
     s &: (A\to Q)\to A,   & s(g)&\defeq(i(R,g),\refl_{ER}),\\
     r &: A\to(A\to Q),   & r(x,p)&\defeq\tr_D(p,\pi_2(j(x))).
\end{align*}
Here $i(R,g)$ abbreviates $i((R,g))$. The source of the transport is
$D(E(\pi_1(j(x))))$. For $x=i(R,g)$, the law $j(i(R,g))\equiv(R,g)$
makes $\refl_{ER}$ well typed in $s(g)$ and reduces the function
being transported to $g$. Thus
\[
              r(s(g))\equiv\tr_D(\refl_{ER},g)\equiv g.
\]
Proposition~\ref{p:retract} finishes the proof.
\end{proof}

Neither contractibility of the labels nor contractibility of their
arities enters the calculation \eqref{eq:unfoldE}. These conditions
will help us construct $W$ and $\out$. The actual resizing step is
\eqref{eq:split}, for the single type $T$ associated to $\QB$.

\section{Strict codes and the tree constructors}\label{s:tree}

\subsection{Naming a contractible type}\label{s:codes}
We use a contractible type $K:\V$ and a family $\El:K\to\V$
equipped in every context with the naming operation
\begin{equation}\label{eq:name}
 X:\V,\ c:\C(X)\quad\longmapsto\quad
 \tagg(X,c):K,\qquad \El(\tagg(X,c))\equiv X .
\end{equation}
For comparison, take $K=\pt$ and decode its only label as $\pt$.
Univalence gives $\pt=X$ for every contractible $X$. With these
codes the last equation in \eqref{eq:name} would hold up to a path.
The diagonal uses the judgmental equation to take $i$ and $j$
in \eqref{eq:split} to be identity functions.

\begin{lemma}\label{l:codes}
Each of the three rules in Section~\ref{s:rules} supplies
\eqref{eq:name} with $K$ contractible. In any such family, every
$\El(k)$ is contractible.
\end{lemma}
\begin{proof}
For $\RR1$ and $\RR3$ take
\[
        K\defeq\sum_{Y:\U_0}(\pt=Y),\qquad \El(Y,p)\defeq Y .
\]
This is a based path space, hence contractible. Given $X:\V$ and
$c:\C(X)$, it suffices to obtain the judgment $X:\U_0$.
Indeed, the center of $X$ then gives an equivalence $\pt\simeq X$
in $\U_0$. Univalence gives $p:\pt=X$ there. The name $(X,p)$
decodes to $X$ by projection, independently of how $p$ computes.

For $\RR1$ use that $X$ is a proposition. For $\RR3$ use that $X$
is a set and the map $m:\pt\to X$ with value $\pi_1c$ is surjective.
Over $x:X$ its fiber contains $(*,\pi_2c(x))$. Both uses of resizing
therefore concern the same contractible $X$.

For $\RR2$ take pointed propositions in $\V$,
\begin{equation}\label{eq:pointed}
     K\defeq\sum_{P:\Omega_1}\pi_1P,\qquad
     \El(P,x)\defeq\pi_1P .
\end{equation}
The judgment $\Omega_1:\U_0$ places the base of this sum in $\V$
by cumulativity. Its fibers already lie in $\V$, so $K:\V$.
To contract $K$, take the pointed unit proposition as center.
For $((X,h),x):K$ the point $x$ and $h:\Prp(X)$ give an
equivalence $\pt\simeq X$. Univalence for $\V$ gives a path of
first coordinates, formed in $\U_2$. After transport, the proofs of
propositionality agree since $\Prp(X)$ is a proposition. The points
then agree since $X$ is a proposition. The dependent sum path rule,
first for $\Omega_1$ and then for $K$, gives the desired contraction.
The path construction can be performed at the original universe
level of the sum, since the identity type is unchanged by resizing.
In fact, even the judgment $\Omega_1:\V$ suffices here.
For $c:\C(X)$ take
\[
              \tagg(X,c)\defeq ((X,h_c),\pi_1c),
\]
where $h_c:\Prp(X)$ follows from $c$. Twice projecting returns $X$.
Here $X$ itself has remained in $\V$ throughout.

Finally, $\El(\tagg(K,c_K))\equiv K$ for a contraction $c_K$ of $K$.
Transport $c_K$ along a path from $\tagg(K,c_K)$ to $k$ in the
family $l\mapsto\C(\El(l))$. This proves the last assertion.
\end{proof}

The Russell convention is relevant in this proof. For example, the
same expression $X$ can occur in a large type and as the small first
coordinate of a pair. In a Tarski presentation the corresponding
hypothesis is strict decoding as in \eqref{eq:name}, or just the
strict retraction \eqref{eq:split} when applying Theorem~\ref{t:diag}.

\subsection{Inspecting a node}\label{s:inspect}
\begin{lemma}\label{l:out}
Suppose $K$ is contractible. For the higher inductive type
\eqref{eq:hit}, $W$ is contractible and there is a map
$\out:W\to\F(W)$ with
\[
                     \out(\nd(k,u))\equiv (k,u).
\]
\end{lemma}
\begin{proof}
The constructor $\sq$ contracts $W$ to $\lc$. Consequently
$\El(k)\to W$ is contractible for each $k$, and the contraction
of $K$ gives a center $b$ and a contraction of $\F(W)$.

Use the dependent eliminator with constant motive $\F(W)$.
The leaf method returns $b$. The node method receives
\[
         k:K,\qquad u:\El(k)\to W,\qquad
         h:\prod_{t:\El(k)}\F(W)
\]
and returns $(k,u)$. The path method asks us to identify two
elements of $\F(W)$ after transport in the constant motive.
Contractibility supplies this path. Point computation at the node
gives the displayed equation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:rr}]
Choose the codes of Lemma~\ref{l:codes} for the rule in question.
Lemma~\ref{l:out} supplies \eqref{eq:out} with $E=\id_W$.
Apply Theorem~\ref{t:diag} to $Q=\QB$. The type $T$ belongs to
$\V$ since $W,\QB$ and all $\El(k)$ do. Let $c_T$ be its contraction
and take $k=\tagg(T,c_T)$. By \eqref{eq:name}, both $i$ and $j$ in
\eqref{eq:split} can be the identity on $T$. The resulting judgmental
fixed point of $N$ contradicts Corollary~\ref{c:fixed}.
\end{proof}

The node method discards $h$ and retains $u$. A fold receiving only
the recursive results would have to reconstruct the branches.
Likewise, truncating an ordinary type of trees after its formation
supplies a constructor whose input consists of ordinary trees.
In \eqref{eq:hit} the branches already take values in the contracted
type. This is what permits the projection from $T$ to be used as
the branch map in \eqref{eq:unfold}.

\subsection{Localization}\label{s:local}
The same pair of operations occurs in the five-constructor
localization of Lumsdaine and Shulman \cite[Example~12.21]{LS}.
We spell out the instance since it is the computation of a particular
constructor that matters. Here $A+B$ denotes the dependent sum
over $\B$ with fibers $A$ and $B$.

\begin{corollary}\label{c:loc}
Theorem~\ref{t:rr} holds with \eqref{eq:hit} replaced by the
following localization in $\V$, with dependent elimination and
judgmental point computation. Take the codes of Lemma~\ref{l:codes},
and put $I\defeq\pt+K$. Define $S:I\to\V$ by coproduct elimination,
so that for $z:\pt$ and $k:K$,
\[
        S_{\mathrm{inl}(z)}\equiv\no,\qquad
        S_{\mathrm{inr}(k)}\equiv\El(k).
\]
Localize $\pt$ at the maps $f_i:S_i\to\pt$ given by $f_i(s)\defeq *$.
\end{corollary}
\begin{proof}
Write $W=L_f\pt$. Besides $\mathsf{loc}:\pt\to W$ there are two
operations $\ext_i,\ext'_i:(S_i\to W)\to(\pt\to W)$, with paths
\[
    g(s)=\ext_i(g)(f_i(s)),\qquad
    h(t)=\ext'_i(h\circ f_i)(t)
\]
for $g:S_i\to W$, $h:\pt\to W$, $s:S_i$ and $t:\pt$.
Take $i\defeq\mathrm{inl}(*)$ and $h$ constant at $w:W$.
The second path at $*$ goes from $w$ to $\ext'_i(h\circ f_i)(*)$.
Function extensionality identifies $h\circ f_i$ with the empty
map $!:\no\to W$. Applying $g\mapsto\ext'_i(g)(*)$ and composing
gives a path from $w$ to the same point $\ext'_i(!)(*)$ for every
$w$. Inverting these paths contracts $W$.

Set $\nd(k,u)\defeq\ext_{\mathrm{inr}(k)}(u)(*)$. Eliminate into
the constant contractible motive $\F(W)$. For $\ext_i(g)(t)$
the method receives $g$ itself and the induction hypotheses.
Use dependent case analysis on $i$. In the right summand
$g:\El(k)\to W$ by computation, so return $(k,g)$. In the left
summand and at $\mathsf{loc}$ and $\ext'$ return a fixed center.
Contractibility supplies both path methods. We obtain
$\out(\nd(k,u))\equiv(k,u)$ without transporting $u$, and
Theorem~\ref{t:rr} applies.
\end{proof}

The universal property of localization determines maps up to homotopy.
It alone does not prescribe the value of $\out$ by conversion.

\section{An open computation for natural numbers}\label{s:nat}

There is a way to store one layer of a tree at each finite depth.
The difficulty in reading a branch is that the root labels at two
successive depths need not be judgmentally equal. We store a map from
the earlier branch type to the later one. At a newly formed node all
these maps will be identities.

Assume $\NN:\U_0$ with dependent elimination into families of
types in $\U_2$ and below. Write $\rec_X(t,d,n):X_n$ for the eliminator with
motive $X:\NN\to\V$, initial value $t:X_0$ and step
$d:\prod_n X_n\to X_{n+1}$. The extra computation we use is
\begin{equation}\label{eq:nat}
        \rec_{\lambda i.\,B}(t,\lambda i\,x.\,x,n)\equiv t
        \qquad(n:\NN).
\end{equation}
We need this law only for the eliminator below, in context
$k:K,t:\El(k),n:\NN$ with $B\equiv\El(k)$, and under substitution. At each numeral \eqref{eq:nat} follows from
the usual rules. Here $n$ is a variable. For instance, strict uniqueness
of recursion for a natural numbers object in every context implies
this law when the constant-motive eliminator interprets that recursion.
The constant map at $t$ satisfies its two equations.

\begin{theorem}\label{t:nat}
With \eqref{eq:nat}, each of $\RR1$, $\RR2$ and $\RR3$ separately
yields $\no$ in the core with natural numbers. This construction uses
neither higher inductive types nor judgmental $\eta$ for products
or sums.
\end{theorem}
\begin{proof}
Fix the family of Lemma~\ref{l:codes}. Define $A_0\defeq\pt$ and
$A_{n+1}\defeq\F(A_n)$. An element of $A_{n+1}$ describes a root
and a branch of depth $n$ at each input. Define
$L_n:A_n\to A_{n+1}\to\V$ by $L_0(a,b)\defeq\pt$ and
\begin{equation}\label{eq:links}
 L_{n+1}((k,u),(l,v))\defeq
 \sum_{d:\El(k)\to\El(l)}
        \prod_{t:\El(k)} L_n(u(t),v(d(t))).
\end{equation}
The recursion for $A$ has target $\V:\U_2$. The motive for $L$
has value $A_n\to A_{n+1}\to\V$ in $\U_2$ at $n$. The resulting
types $A_n$ and $L_n(a,b)$ themselves lie in $\V$.
The pairs on the left of \eqref{eq:links} abbreviate projections of
the arguments. Thus the successor clause computes even at variable
arguments. The types $A_n$ are contractible by induction, using
contractibility of $K$. Every $L_n(a,b)$ is contractible as well.
In the successor step the base of the sum is contractible because
$\El(l)$ is, and the fibers are contractible by induction.

We may therefore take the contractible type
\begin{equation}\label{eq:sequence}
       W\defeq\sum_{a:\prod_{n:\NN} A_{n+1}}
                    \prod_{n:\NN} L_{n+1}(a_n,a_{n+1}).
\end{equation}
For $w:W$ write $a_n=(\pi_1w)(n)$ and $h_n=(\pi_2w)(n)$,
with projections denoted by $(k_n,u_n)$ and $(d_n,b_n)$ respectively.
In particular,
\[
 d_n:\El(k_n)\to\El(k_{n+1}),\qquad
 b_n(t):L_n(u_n(t),u_{n+1}(d_n(t))).
\]
Starting at $t:\El(k_0)$ follow this branch by dependent recursion
with $t_n\defeq\rec_{\lambda i.\,\El(k_i)}(t,\lambda i.\,d_i,n)$.
Thus $t_0\equiv t$ and $t_{n+1}\equiv d_n(t_n)$. Set
\begin{equation}\label{eq:read}
 \out(w)\defeq
 \bigl(k_0,\lambda t.\,
    (\lambda n.\,u_{n+1}(t_{n+1}),\lambda n.\,b_{n+1}(t_{n+1}))\bigr).
\end{equation}
The shift by one drops the depth-zero branch. The second sequence
links consecutive terms of the first, since its $n$th entry ends at
$u_{n+2}(d_{n+1}(t_{n+1}))\equiv u_{n+2}(t_{n+2})$.

Conversely, given $k:K$ and $v:\El(k)\to W$, prepend a root to each
finite approximation. For $t:\El(k)$ define
\[
 \begin{array}{ll}
   U_0(t)\defeq *, & U_{n+1}(t)\defeq(\pi_1(v(t)))(n),\\
   B_0(t)\defeq *, & B_{n+1}(t)\defeq(\pi_2(v(t)))(n).
 \end{array}
\]
Then $U_n(t):A_n$ and $B_n(t):L_n(U_n(t),U_{n+1}(t))$.
Equation~\eqref{eq:links} lets us take
\[
      \nd(k,v)\defeq
       \bigl(\lambda n.\,(k,\lambda t.\,U_n(t)),
             \lambda n.\,(\id_{\El(k)},\lambda t.\,B_n(t))\bigr).
\]

On this node the motive of the branch recursion computes to the
constant family at $\El(k)$ and the step to $\lambda i\,x.\,x$.
Equation~\eqref{eq:nat} gives $t_n\equiv t$ under the abstractions
in \eqref{eq:read}. The successor clauses for $U$ and $B$ now give
\[
 \out(\nd(k,v))\equiv(k,\lambda t.\,E(v(t))),\qquad
 E(w)\defeq\bigl(\lambda n.\,(\pi_1w)(n),\lambda n.\,(\pi_2w)(n)\bigr).
\]
The second coordinate of $E(w)$ has the required type because
$(\lambda m.\,a_m)(n)\equiv a_n$ at both indices of each link.
Replacing $w$ by $E(w)$ therefore leaves $k_i,u_i,d_i,b_i$
unchanged by computation, even for a variable $i$. In particular
the motive and the step in $t_n$ compute to the same abstractions.
Hence $\out(Ew)\equiv\out(w)$ without identifying $E(w)$ with $w$.
This proves \eqref{eq:out}. Apply Theorem~\ref{t:diag} with $Q=\QB$,
using \eqref{eq:name} for the resulting $T$, and then
Corollary~\ref{c:fixed}.
\end{proof}

Ordinary induction gives a path $t_n=t$ in the constant family.
Using that path in \eqref{eq:read} would leave a transport at an
open index. The map $E$ accounts for writing out a pair of functions,
but it does not remove such a transport.

\section{Extending a section at one point}\label{s:models}

A lifting property can supply the retraction of
Proposition~\ref{p:retract} directly. We first identify the value
that a section would have to take at a single point.

\begin{proposition}\label{p:point}
Let $K:\V$ and $\El:K\to\V$. Put
\[
       D\defeq\sum_{k:K}\El(k),\qquad F\defeq D\to\QB .
\]
Suppose $a:K$ and $i:F\to\El(a)$, $j:\El(a)\to F$ satisfy
$j(i(g))\equiv g$. A section
\[
        b:\prod_{k:K}(\El(k)\to F)
        \quad\text{with}\quad b(a)(x)\equiv j(x)
\]
yields a term of $\no$.
\end{proposition}
\begin{proof}
Define $s(g)\defeq(a,i(g))$ and $r(y)\defeq b(\pi_1y)(\pi_2y)$.
Then $r:D\to(D\to\QB)$ and $r(s(g))\equiv j(i(g))\equiv g$.
Apply Proposition~\ref{p:retract} with $A=D$.
\end{proof}

The type $F$ is contractible for any $D$. Thus a strict name
$a=\tagg(F,c_F)$ gives the required data with $i=j=\id_F$.
Every fiber of the family in Proposition~\ref{p:point} is itself
contractible. The section $b(k)(x)\defeq\pi_1c_F$ agrees with $\id_F$ at $a$
up to a path. Requiring literal agreement changes the
extension problem.

\begin{corollary}\label{c:model}
Consider a split model of the core and one of the three rules
in a model category, with fibrant contexts and display maps that are
fibrations. In every context suppose semantic terms correspond
bijectively to sections of their display maps, strictly compatibly
with substitution. Assume internally contractible closed types are
weakly contractible and $\no$ has no global point. Then the point
$a:1\to K$ constructed above for the chosen rule cannot be a cofibration.
\end{corollary}
\begin{proof}
The map $K\to 1$ is a weak equivalence by Lemma~\ref{l:codes},
so its section $a$ is also a weak equivalence. Write
$B(k)=\El(k)\to F$. If $a$ were a cofibration, the square
\[
\begin{tikzcd}[row sep=large,column sep=huge]
  1 \arrow[r,"{(a,\id_F)}"] \arrow[d,"a"'] &
  K.B \arrow[d,"p_B"] \\
  K \arrow[r,"\id_K"'] \arrow[ur,dashed,"\bar b" description] & K
\end{tikzcd}
\]
would admit the indicated lift, since the display map of the
context extension $K.B$ is a fibration. The section represents
$k:K\vdash\bar b(k):B(k)$. The upper triangle says that its
substitution at $a$ and $\id_F$ have the same section. Thus they
are equal as semantic terms. Taking
$b=\lambda k.\,\bar b(k)$ gives $b(a)(x)\equiv x$ in the model.
Proposition~\ref{p:point} now supplies a global point of $\no$.
\end{proof}

In the full Kan interpretation all points are monomorphisms and
hence cofibrations. Under the other hypotheses of the corollary
the obstruction therefore applies independently
of the cardinal chosen to bound the small fibrations.

For $\RR1$ one can also see the failure by counting vertices.
Suppose the small universe
requires fewer than $\kappa_0$ simplices in every degree over each
simplex of the base \cite[Definition~2.1.3]{KL}. Take a group $G$
of cardinality $\kappa_0$ in a larger universe. For the nerve $BG$
of its one-object groupoid, using the exponential path object,
the vertices of $\sum_{x:BG}(*=x)$ are the arrows with source $*$, hence are in bijection with $G$.
This contractible type already exceeds the bound in degree zero.
Corollary~\ref{c:model} explains why altering the bound alone cannot
suffice while the lifting hypotheses persist.

\section{Reduction in the intensional core}\label{s:loop}

We now drop the tree constructors, the extra computation for natural
numbers and the extension hypothesis. Strict naming still gives a code to a
contractible product indexed by the entire type of codes. This is
enough to reproduce the looping term of Hurkens \cite{Hur} in the
form analyzed by Barthe and Coquand
\cite[\S 3.3, Definition~14 and Theorem~15]{BC}.
We give the calculation since the difference between its successive
terms matters here.

We write raw abstractions as $\lambda x:A.\,t$, inserting omitted
domains as specified by the types below. Expand definitions by
capture-avoiding substitution. We count only $\beta$-contractions,
including those under binders, and keep all primitive symbols inert.
Strict decoding is used in typing these terms.

\begin{proposition}\label{p:loop}
Assume \eqref{eq:name} with $K$ contractible. For a contractible
$Q:\V$ and a variable $f:Q\to Q$ there are terms $Y_n:Q$, indexed
by external natural numbers, with
\begin{equation}\label{eq:step}
                  Y_n\longrightarrow_\beta^+ f(Y_{n+1})
\end{equation}
after expansion of definitions. The expanded term $Y_0$ has no
normal form for full $\beta$-reduction with the remaining primitives
inert. In particular, each of the three rules precludes strong
normalization for reduction containing these steps.
\end{proposition}

\begin{proof}
Write $PX\defeq X\to K$ for a type $X:\V$. Precomposition reverses the
direction of a map, so applying $P$ twice restores it. Following
\cite[\S\S 2.2 and 3.1]{CoqH}, put
\[
 U\defeq\prod_{k:K}
       \bigl((P(P(\El(k)))\to\El(k))\to P(P(\El(k)))\bigr).
\]
Since $K$ is contractible, so are $PX$, $P(PX)$ and $U$. Choose
$u=\tagg(U,c_U)$ with $\El(u)\equiv U$. Define
\begin{align*}
 \tau &:P(PU)\to U, & \tau(t)(k,a,p)&\defeq
                    t(\lambda x.\,p(a(x(k,a)))),\\
 \sigma &:U\to P(PU), & \sigma(x)&\defeq x(u,\tau),\\
 \rho &:U\to U, & \rho(x)&\defeq\tau(\sigma(x)).
\end{align*}
Here and below multiple arguments denote successive applications.
The substitution $k=u$, $a=\tau$ gives
\begin{equation}\label{eq:rho}
 \sigma(\tau(t))(p)\equiv t(p\circ\rho),\qquad
 \sigma(\rho x)(p)\equiv\sigma(x)(p\circ\rho).
\end{equation}

Write $[Z]$ for the name of a contractible type $Z$ with the
contraction described below. Define $\Ind:PU\to K$ and $o:U$ by
\[
 \Ind(p)\defeq
 \left[\prod_{x:U}\bigl(\El(\sigma(x)(p))\to\El(p(x))\bigr)\right],
 \qquad o\defeq\tau(\Ind).
\]
For $x:U$ define a type $D(x)$ and a code $\Delta(x)$ by
\[
 D(x)\defeq\prod_{p:PU}
   \bigl(\El(\sigma(x)(p))\to\El(p(\rho x))\bigr),\qquad
 \Delta(x)\defeq[D(x)\to Q].
\]
All codomains $\El(k)$ are contractible by Lemma~\ref{l:codes}.
Thus the displayed products are contractible by function
extensionality, as is $D(x)\to Q$. In particular
$\El(\Delta(x))\equiv D(x)\to Q$.

The two functions driving the reduction are
\begin{align*}
 H &:\El(\Ind(\Delta)),\\
 H&\defeq \lambda x:U.\,\lambda a:\El(\sigma(x)(\Delta)).\,\lambda b:D(x).\\
 &\hspace{4em} f\bigl(b(\Delta,a,\lambda p:PU.\,b(p\circ\rho))\bigr),\\[2pt]
 L &:\prod_{p:PU}\bigl(\El(\Ind(p))\to\El(p(o))\bigr),\\
 L&\defeq \lambda p:PU.\,\lambda h:\El(\Ind(p)).\,h(o,\lambda x:U.\,h(\rho x)).
\end{align*}
For $H$, we have $a:\El(\sigma(x)(\Delta))$ and $b:D(x)$.
Thus $b(\Delta,a):D(\rho x)\to Q$. Its argument has the required
type because $b(p\circ\rho)$ takes an element of
$\El(\sigma(x)(p\circ\rho))\equiv\El(\sigma(\rho x)(p))$
to an element of $\El(p(\rho(\rho x)))$.
For $L$, the missing argument of $h(o)$ has type
$\El(\sigma(o)(p))\equiv\El(\Ind(p\circ\rho))$.
Equation~\eqref{eq:rho} gives exactly this type to
$\lambda x.\,h(\rho x)$.

Write $\rho^m x$ for $m$ nested applications of $\rho$ to $x$,
and $p\circ\rho^m$ for $\lambda z:U.\,p(\rho^m z)$ when $m\geq1$.
Set
\begin{align*}
 a_n&\defeq\lambda x:U.\,H(\rho^{n+1}x),&
 b_n&\defeq\lambda p:PU.\,L(p\circ\rho^{n+1}),\\
 Y_n&\defeq H(\rho^n o,a_n,b_n).
\end{align*}
Iterating \eqref{eq:rho} gives
\[
        \sigma(\rho^n o)(p)\equiv\Ind(p\circ\rho^{n+1}).
\]
Consequently $a_n:\El(\sigma(\rho^n o)(\Delta))$ and
$b_n:D(\rho^n o)$. For the latter, $L(p\circ\rho^{n+1})$ sends
a proof of $\El(\Ind(p\circ\rho^{n+1}))$ to a term of
$\El(p(\rho^{n+1}o))$.

Let $p_n\defeq\Delta\circ\rho^{n+1}$. Since $a_n:\El(\Ind(p_n))$,
\[
 L(p_n,a_n):\El(p_n(o))\equiv D(\rho^{n+1}o)\to Q .
\]
This accounts for the third argument $b_{n+1}$ of $L$ below.
When we expand $L$, $a_n(o)$ first takes
$\lambda x.\,a_n(\rho x)$ of type
$\El(\sigma(o)(p_n))\equiv\El(\Ind(p_n\circ\rho))$.
Writing the number of contractions over each arrow, we get
\begin{align*}
 Y_n
   &\xrightarrow{3} f\bigl(b_n(\Delta,a_n,\lambda p:PU.\,b_n(p\circ\rho))\bigr)\\
   &\xrightarrow{3} f\bigl(L(\Delta\circ\rho^{n+1},a_n,b_{n+1})\bigr)\\
   &\xrightarrow{2} f\bigl(a_n(o,\lambda x:U.\,a_n(\rho x),b_{n+1})\bigr)\\
   &\xrightarrow{2} f\bigl(H(\rho^{n+1}o,a_{n+1},b_{n+1})\bigr).
\end{align*}
The first arrow consumes the three arguments of $H$.
The second contracts $b_n(\Delta)$ and makes two steps under
$\lambda p:PU$. There the argument of $L$ becomes
\[
  \lambda z:U.\,(\lambda y:U.\,p(\rho y))(\rho^{n+1}z)
  \longrightarrow_\beta \lambda z:U.\,p(\rho^{n+2}z).
\]
The third arrow consumes the two arguments of $L$. The last
contracts $a_n(o)$ and $a_n(\rho x)$, the latter under $\lambda x:U$.
Since $\rho^{n+1}(\rho x)$ is literally $\rho^{n+2}x$, the result
is $f(Y_{n+1})$ up to renaming bound variables. No decoding step
occurs in these ten contractions.

Iteration exposes arbitrarily many occurrences of the free head
variable $f$. To rule out a full $\beta$-normal form, erase just
the domains of abstractions. Retain applications and encode inert
binding forms by constants, for instance
$|\prod_{x:A}B|=\mathsf{Pi}\,|A|\,(\lambda x.\,|B|)$.
This erasure commutes with substitution. A step inside a discarded
domain disappears and every other step gives a $\beta$-step.
Erasure creates no new redex, since it preserves abstraction heads
and the auxiliary binders are arguments of inert constants.
A normal form would therefore erase to a normal form. By confluence of
ordinary $\beta$-reduction \cite{CR}, the erased normal form would
then be a reduct of $f^n(|Y_n|)$ for every $n$. No reduction can
remove any of those outer applications of $f$. A finite term cannot
have all these prefixes.
\end{proof}

\begin{corollary}\label{c:erase}
Suppose conversion at a common type identifies terms whenever their
lambda-domain erasures are raw $\beta$-convertible. Under this
additional convention each of the three rules yields $\no$ in the core.
\end{corollary}
\begin{proof}
Write $|H|=\lambda x.H'$ and $|L|=\lambda p.L'$ with fresh binder
names. The only occurrences of $x$ and $p$ in the respective bodies
were in abstraction domains. Thus $x$ is not free in $H'$ and $p$
is not free in $L'$. Contracting under the outer abstraction in
$|a_n|$ gives $\lambda x.H'$, and similarly $|b_n|$ reduces to
$\lambda p.L'$. Discarding the first argument of $|H|$ gives
the common reduct
\[
        |Y_n|\longrightarrow_\beta^*
                H'\,(\lambda x.H')\,(\lambda p.L').
\]
We compare only $Y_0$ and $Y_1$, both of type $Q$.
The extra convention and \eqref{eq:step} give
$Y_0\equiv f(Y_1)\equiv f(Y_0)$. Substitute $\QB$ for $Q$ and $N$
for $f$, and apply Corollary~\ref{c:fixed}.
\end{proof}

With domains retained, the binder for $a$ in $H$ has type
$\El(\sigma(x)(\Delta))$, and the binder for $h$ in $L$ has type
$\El(\Ind(p))$. They remember the arguments discarded in the last
proof. The reduction alone gives $Y_0\equiv N(Y_1)$ at the Boolean
test. The projection argument requires a return to the \emph{same}
point. Thus the calculation leaves the consistency of the fully typed
core with strict resizing undecided here.

\appendix
\section{Agda formalizations}\label{s:agda}

The three files use only built-ins. Each enables \texttt{-{}-rewriting}
for the judgmental equations indicated below. Run
\texttt{agda -{}-no-libraries} followed by the filename with Agda
2.6.4.3 or 2.8.0. The passage from resizing judgments to codes
is proved in Lemma~\ref{l:codes}. No universe inference rule is
added to Agda's kernel. The general conjugacy formula, localization
and the model argument are proved in the text. These checks assume
the indicated rewrites and establish no general confluence result.

\paragraph{CubicalResizing.agda.}
Given $K,\El,\tagg$ and the rewrite \eqref{eq:name},
\texttt{Obstruction} takes a contraction of $K$ and defines
\eqref{eq:hit} and $\out$ by cubical pattern matching.
Cubical paths express contractions and the loop built with
\texttt{Glue}. Inductive equality in \eqref{eq:e} allows transport
to compute at reflexivity. The declarations \texttt{unfold},
\texttt{strict} and \texttt{compute} use reflexivity.

\paragraph{StrictResizing.agda.}
This module uses \texttt{-{}-without-K} and disables record $\eta$
for pairs. Agda retains function $\eta$. The module assumes function
extensionality, a Boolean loop sending
$0$ to $1$, and contractible $K$ with family $\El$.
\texttt{Tree} assumes a case operation into propositions computing
at nodes. \texttt{Sequence} takes contractions of the decodings,
assumes \eqref{eq:nat} for every $B:\V$ and checks \eqref{eq:out}
in \texttt{observe}. Section~\ref{s:nat} isolates the instances needed.
Each assumes \eqref{eq:split} as a rewrite for its own $T$ at $Q=\QB$
and verifies that the resulting path projects to reflexivity.

\paragraph{CoreLoop.agda.}
With \texttt{-{}-without-K}, function extensionality, contractible
$K$ and the rewrite \eqref{eq:name}, this module derives contractibility
of the decodings. Here $D(x)$ is itself coded. The declarations \texttt{step0} and \texttt{step1}
check the conversions in \eqref{eq:step} for $n=0,1$ by reflexivity.
The directed reductions, the absence of a normal form and the
erasure argument are proved in Section~\ref{s:loop}.

\end{document}